\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.15in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Ci}{\mathbb{C}_\infty}
\newcommand{\F}{\mathbb{F}}
\title[Number field analogues of $t$-motives with $N\neq0$]{Number field analogues of Anderson $t$-motives with
$N\neq0$:\\ Logachev's exterior pseudopowers are motives}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID 0009-0009-1526-1178}
\date{November 22, 2026}
\begin{document}
\begin{abstract}
Anderson $t$-motives of rank $r$ and dimension $n$ whose nilpotent operator $N$ vanishes are the function field
analogues of abelian varieties of dimension $r$ with multiplication by an imaginary quadratic field $K$ and signature
$(n,r-n)$. Grishkov and Logachev asked for the number field analogue when $N\neq0$, proposed as a test case a polarized Hodge
structure of weight $3$, the ``second exterior pseudopower'' of such an abelian variety, and asked whether it is the
Betti realization of a Grothendieck motive. We show that it is: it is the period structure of the Chow motive
$\Lambda^2_Kh_1(A)\otimes_Kh_1(E)$, where $E$ is an elliptic curve with complex multiplication by $K$. More generally,
the Jordan type of $N$ on the Lie algebra of a $t$-motive is given by the elementary divisors of $\tau$ at $T=\theta$,
and these behave additively under exterior and tensor powers; on the number field side, the Hodge numbers of the
$K$-eigenspaces of $\Lambda^k_Kh_1(A)\otimes_Kh_1(E)^{\otimes(k-1)}$ are given by exactly the same numbers. This yields a
dictionary in which the Jordan blocks of $N$ correspond to the Hodge types of one $K$-eigenspace.
\end{abstract}
\maketitle

\section{The question}
Let $\Ci$ be the completion of an algebraic closure of $\F_q((1/\theta))$. An Anderson $t$-motive $M$ of rank $r$ and
dimension $n$ is a left $\Ci[T,\tau]$-module, free of rank $r$ over $\Ci[T]$ and of rank $n$ over $\Ci\{\tau\}$, such
that $(T-\theta)^\ell M\subset\tau M$ for some $\ell$ \cite{A86}, \cite{GL20}. The operator $T-\theta$ is nilpotent on the
$n$-dimensional space $M/\tau M$; this is the operator $N$ (on the Lie algebra of the associated $t$-module $E_M$, which
is dual to $M/\tau M$ compatibly with $T$, so the Jordan type is the same).

Grishkov and Logachev observed that $t$-motives with $N=0$ correspond to abelian varieties $A$ over $\C$ of dimension
$r$ with multiplication by an imaginary quadratic field $K$ (MIQF) of signature $(n,r-n)$ \cite{Lo09}, \cite{GL20}.
Exterior and tensor powers of $t$-motives with $N=0$ usually have $N\neq0$ \cite[\S1.3]{Lo09}, and they asked what
their number field analogues are \cite[\S4.4]{Lo09}. For $n=2$ they wrote down the expected Betti realization of the
analogue of $\Lambda^2M$, a polarized $\Q$-Hodge structure of weight $3$ with multiplication by $K$
\cite[4.4.4]{Lo09}, and asked whether it comes from a Grothendieck motive. We answer this question, and describe a
dictionary between $N$ and Hodge numbers that explains the shape of Logachev's Hodge structure.

\section{The function field side}
Let $\sigma$ be the $q$-Frobenius on coefficients and $\tau^{\rm lin}:\sigma^*M\to M$ the linearization of $\tau$. It
is $\Ci[T]$-linear and injective, with cokernel $M/\tau M$, supported at $T=\theta$. Let $R=\Ci[[T-\theta]]$, a
discrete valuation ring with uniformizer $T-\theta$. By the elementary divisor theorem over $R$ there are integers
$w_1\ge\dots\ge w_r\ge0$ with
\[
M/\tau M\;\cong\;\mathrm{coker}(\tau^{\rm lin}\otimes R)\;\cong\;\bigoplus_{i=1}^rR/(T-\theta)^{w_i},
\qquad\sum_iw_i=n.
\]
We call $w(M)=(w_1,\dots,w_r)$ the \emph{local exponents} of $M$; they are the Hodge--Pink weights of $M$ in the sense of
Pink, up to normalization \cite{HJ20}.

\begin{proposition}\label{prop:jordan}
$N=T-\theta$ acts on $M/\tau M$ with Jordan blocks of sizes the nonzero $w_i$. In particular $N=0$ if and only if all
$w_i\in\{0,1\}$, and then exactly $n$ of them equal $1$.
\end{proposition}

\begin{proof}
On $R/(T-\theta)^{w}$ multiplication by $T-\theta$ is a single nilpotent Jordan block of size $w$.
\end{proof}

For $t$-motives $M,M'$ we consider the $\Ci[T]$-modules $\Lambda^kM$ and $M\otimes M'$ (over $\Ci[T]$) with $\tau$
acting diagonally, as in \cite[\S1.3]{Lo09}; their linearizations are $\Lambda^k\tau^{\rm lin}$ and
$\tau^{\rm lin}\otimes\tau'^{\rm lin}$, and $N$ denotes again $T-\theta$ on the cokernel of $\tau$.

\begin{proposition}\label{prop:powers}
The local exponents of $\Lambda^kM$ are the sums $w_{i_1}+\dots+w_{i_k}$, $i_1<\dots<i_k$, and those of $M\otimes M'$
are the sums $w_i+w'_j$. If $N=0$ on $M$, then $N$ on the cokernel of $\tau$ on $\Lambda^kM$ has, for each $j\ge1$,
exactly $\binom nj\binom{r-n}{k-j}$ Jordan blocks of size $j$; its dimension is $n\binom{r-1}{k-1}$, and $N\neq0$ as
soon as $2\le k$, $n\ge2$ and $k-2\le r-n$.
\end{proposition}

\begin{proof}
Write $\tau^{\rm lin}\otimes R=PDQ$ with $P,Q$ invertible over $R$ and $D=\mathrm{diag}((T-\theta)^{w_i})$. Then
$\Lambda^k(PDQ)=\Lambda^kP\,\Lambda^kD\,\Lambda^kQ$, with $\Lambda^kP,\Lambda^kQ$ invertible and $\Lambda^kD$ diagonal
with entries $(T-\theta)^{w_{i_1}+\dots+w_{i_k}}$; similarly for Kronecker products. If $w$ consists of $n$ ones and
$r-n$ zeros, a $k$-subset containing $j$ indices with $w_i=1$ gives the exponent $j$, and there are
$\binom nj\binom{r-n}{k-j}$ of them. The dimension is $\sum_jj\binom nj\binom{r-n}{k-j}=n\binom{r-1}{k-1}$. Apply
Proposition \ref{prop:jordan}.
\end{proof}

For a Drinfeld module ($n=1$) all exponents of $\Lambda^kM$ are $0$ or $1$, so $N=0$, in agreement with
\cite[\S1.3]{Lo09}. For $n=k=2$, $\Lambda^2M$ has one exponent $2$, $2(r-2)$ exponents $1$ and $\binom{r-2}2$ exponents
$0$: $N$ has one Jordan block of size $2$.

\section{The number field side}
Let $K=\Q(\sqrt{-D})\subset\C$ via a fixed embedding $s$, with conjugate $\bar s$. Let $A=V/L_\mathbb Z$ be a complex
abelian variety of dimension $r$ with $K\subset\mathrm{End}^0(A)$, and $V=V^+\oplus V^-$, where $K$ acts on $V^+$
through $s$ and on $V^-$ through $\bar s$, $\dim V^+=n$. Put $H=H_1(A,\Q)=L_{\mathbb Z}\otimes\Q$, a $K$-vector space of
dimension $r$, and $H_\C=H_+\oplus H_-$ (eigenspaces of $K$ through $s$, $\bar s$). The Hodge decomposition
$H_\C=H^{-1,0}\oplus H^{0,-1}$ has $H^{-1,0}=V$, and $x\in H$ has components $x$ in $V$ and $\bar x$ in $\bar V$; hence
\[
H_+=V^+\oplus\overline{V^-},\qquad H_-=V^-\oplus\overline{V^+},\qquad
x_+=x^++\overline{x^-},\quad x_-=x^-+\overline{x^+}.
\]
So $H_+$ has $n$ classes of type $(-1,0)$ and $r-n$ of type $(0,-1)$: the local exponents $n\times1$, $(r-n)\times0$ of
a $t$-motive with $N=0$. Let $E$ be an elliptic curve with $K\subset\mathrm{End}^0(E)$ acting on $\mathrm{Lie}\,E$
through $s$, and $H_E=H_1(E,\Q)$, so $H_{E,+}$ has type $(-1,0)$ and $H_{E,-}$ type $(0,-1)$.

Let $h_1(A)$, $h_1(E)$ be the degree-one parts of the Chow--K\"unneth decompositions of the Chow motives of $A$ and $E$
\cite{DM91}, with $\Q$-coefficients, so that $K$ acts on them through endomorphisms. Let $\iota$ denote the action of
$\sqrt{-D}$. For two factors of a tensor product of such motives, $e=\frac12\bigl(1-\frac{\iota\otimes\iota}{D}\bigr)$
is an idempotent correspondence: on Betti realizations $\iota\otimes\iota$ acts by $-D$ on $H_\pm\otimes H_\pm$ and by
$D$ on $H_\pm\otimes H_\mp$, so $e$ projects onto the $K$-linear tensor product.

\begin{definition}\label{def:X}
For $1\le k\le r$ let $X_k$ be the direct summand of $h_1(A)^{\otimes k}\otimes h_1(E)^{\otimes(k-1)}$ cut out by the
product of the idempotents $e$ for consecutive factors and of the antisymmetrizer
$\frac1{k!}\sum_{s\in S_k}\mathrm{sgn}(s)\,s$ on the $k$ factors $h_1(A)$; these commute. Informally,
$X_k=\Lambda^k_Kh_1(A)\otimes_Kh_1(E)^{\otimes_K(k-1)}$.
\end{definition}

\begin{theorem}\label{thm:main}
\begin{enumerate}
\item $X_k$ is a Chow motive with $K\subset\mathrm{End}(X_k)\otimes\Q$. Its Betti realization
$H_k=\Lambda^k_KH\otimes_KH_E^{\otimes(k-1)}$ is a polarizable $\Q$-Hodge structure of weight $-(2k-1)$, with
$\dim_KH_k=\binom rk$.
\item The $s$-eigenspace $(H_k)_+$ has the Hodge types $\bigl(-(j+k-1),-(k-j)\bigr)$, $0\le j\le k$, with multiplicity
$\binom nj\binom{r-n}{k-j}$; the $\bar s$-eigenspace is its complex conjugate. Thus the multiset of the $j$ is the
multiset of local exponents of $\Lambda^kM$ for a $t$-motive $M$ of rank $r$, dimension $n$, $N=0$
(Proposition \ref{prop:powers}): the Jordan blocks of $N$ of size $j$ correspond to the classes of type
$(-(j+k-1),-(k-j))$ in $(H_k)_+$.
\item For $k=2$,
\[
H_2^{-3,0}\oplus H_2^{-2,-1}=\Lambda^2V^+\;\oplus\;\bigl(V^+\otimes\overline{V^-}\bigr)\;\oplus\;\Lambda^2V^-,
\]
with $K$ acting through $s$ on the first two summands and through $\bar s$ on the third, and for $l_1,l_2\in L$ and a
generator $e$ of $H_E$ over $K$ the projection of $l_1\wedge l_2\otimes e\in H_2$ to this space is
\[
\Bigl(c_+\,l_1^+\wedge l_2^+;\;c_+\bigl(l_1^+\otimes\overline{l_2^-}-l_2^+\otimes\overline{l_1^-}\bigr);\;
c_-\,l_1^-\wedge l_2^-\Bigr)
\]
for nonzero constants $c_\pm$ (the components of $e$ in the lines $H_{E,+}$ and $H_{E,-}$, in fixed bases).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The idempotents are polynomials with rational coefficients in the graphs of endomorphisms of $A$ and $E$ and in
permutations of factors, hence algebraic correspondences; they commute because $e$ is symmetric in its two factors and
the $e$'s for different pairs commute. The realization functor is a tensor functor, so $H_k$ is the image of the
corresponding projector on $H^{\otimes k}\otimes H_E^{\otimes(k-1)}$, namely $\Lambda^k_KH\otimes_KH_E^{\otimes(k-1)}$.
It is a direct summand of a polarizable Hodge structure of weight $-(2k-1)$, hence polarizable.

(2) $(H_k)_+=\Lambda^kH_+\otimes H_{E,+}^{\otimes(k-1)}$. A wedge of $k$ basis vectors of $H_+$, $j$ of them in $V^+$
(type $(-1,0)$) and $k-j$ in $\overline{V^-}$ (type $(0,-1)$), has type $(-j,-(k-j))$; tensoring with $k-1$ factors of
type $(-1,0)$ gives $(-(j+k-1),-(k-j))$. The count is $\binom nj\binom{r-n}{k-j}$.

(3) The types $(-3,0)$ and $(-2,-1)$ in $\Lambda^2H_+\otimes H_{E,+}$ are $\Lambda^2V^+$ and $V^+\otimes\overline{V^-}$
(via $x\wedge\bar y\mapsto x\otimes\bar y$), and in $\Lambda^2H_-\otimes H_{E,-}$ the only one is
$\Lambda^2V^-\otimes H_{E,-}$, of type $(-2,0)+(0,-1)$. Now $(l_1\wedge l_2)_+=(l_1^++\overline{l_1^-})\wedge
(l_2^++\overline{l_2^-})$, whose components in $\Lambda^2V^+$ and $V^+\otimes\overline{V^-}$ are $l_1^+\wedge l_2^+$ and
$l_1^+\otimes\overline{l_2^-}-l_2^+\otimes\overline{l_1^-}$, and $(l_1\wedge l_2)_-=(l_1^-+\overline{l_1^+})\wedge
(l_2^-+\overline{l_2^+})$ has component $l_1^-\wedge l_2^-$ in $\Lambda^2V^-$. Multiply by the components $c_\pm$ of
$e$.
\end{proof}

\begin{corollary}\label{cor:logachev}
Logachev's second exterior pseudopower \cite[4.4.4]{Lo09} is the Betti realization of the Chow motive $X_2$. Precisely,
his space $V_2=\lambda^2(V^+)\oplus(V^+\otimes\mathfrak i(V^-))\oplus\lambda^2(V^-)$, with his $K$-action and his map
$\lambda^2(L)\to V_2$ (exterior square over $K$), is identified with $H_2^{-3,0}\oplus H_2^{-2,-1}$ and the map of
Theorem \ref{thm:main}(3), by the $\C$-linear automorphism of $V_2$ which multiplies the first two summands by $c_+$
and the third by $c_-$; his types $V^{3,0},V^{2,1}$ are our $H_2^{-3,0},H_2^{-2,-1}$ with the opposite sign
convention. In particular it is the Betti realization of a Grothendieck motive, which answers the question of
\cite[\S4.4]{Lo09}.
\end{corollary}

\begin{proof}
Compare Theorem \ref{thm:main}(3) with \cite[4.4.4]{Lo09}: $\mathfrak i(W)$ there is the complex conjugate space
$\overline W$, and the three components of the map agree after the scaling.
\end{proof}

\section{A dictionary}
\begin{remark}
Propositions \ref{prop:jordan}, \ref{prop:powers} and Theorem \ref{thm:main} suggest the following dictionary, which
extends the one of \cite{Lo09} for $N=0$:
\begin{center}
\begin{tabular}{ll}
$t$-motive $M$ of rank $r$ & motive with $K$-action, $\dim_K=r$\\
local exponents $w_1,\dots,w_r$ & Hodge types $(-(w_i+a),-(b-w_i))$ of the $s$-eigenspace\\
Jordan block of $N$ of size $j$ & class of type $(-(j+a),-(b-j))$\\
$N=0$ & two consecutive types: an abelian variety with MIQF\\
$\Lambda^kM$, $M\otimes M'$ & $\Lambda^k_K$, $\otimes_K$ (with a twist by $h_1(E)$)
\end{tabular}
\end{center}
Both sides are additive under exterior and tensor products. For $n=1$ the exponents of $\Lambda^kM$ are $0$ and $1$,
and $X_k$ has two consecutive Hodge types in each eigenspace, so it is, up to a Tate twist, the $h_1$ of an abelian
variety with MIQF: this is Logachev's exterior power $\lambda^k(A)$ of \cite[\S3]{Lo09}.
\end{remark}

\begin{question}
Which exponent data $(w_1,\dots,w_r)$ occur for $t$-motives, and does every such datum occur for a motive (or a
polarizable Hodge structure) with multiplication by $K$ in the sense above? Is there an analogue, on the number field
side, of the lattice of a $t$-motive with $N\neq0$ \cite{GL18} beyond the case $k=2$ treated here?
\end{question}

\section*{Status}
Propositions \ref{prop:jordan}, \ref{prop:powers}, Theorem \ref{thm:main} and Corollary \ref{cor:logachev} are proved
here; the arguments are elementary (elementary divisors over a discrete valuation ring, eigenspace decompositions,
Chow--K\"unneth decomposition of abelian varieties). The construction of $X_k$ is standard, and it may well be what
Nekov\'a\v{r} had in mind; the identification with Logachev's Hodge structure and the correspondence between Jordan
blocks and Hodge types are, as far as a search of the literature shows, not written elsewhere, but their novelty has
not been checked beyond that search. The ancillary file \texttt{VERIF\_pseudopuissances.py} checks Proposition
\ref{prop:powers} on random matrices conjugated by random unimodular matrices over $\Q[T]$, and the count of Hodge
types for $r\le7$. These results have not been checked by anyone else.

\subsection*{Acknowledgements}
The computations and the writing were carried out with the assistance of Claude (Anthropic).

\end{document}